\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Universality of transfer complexes}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Universality of Transfer Complexes: Exact Coordinate Lifts and Local-Global Separation},
  pdfkeywords={matroids, q-matroids, primary submodules, covering width, simplicial complexes}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\W}{\mathcal W}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\bw}{\overline w}
\newcommand{\cx}{\mathscr K}
\newcommand{\lift}[1]{\widehat{#1}}
\DeclareMathOperator{\Ass}{Ass}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Span}{span}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Universality of Transfer Complexes:\\[2pt]
Exact Coordinate Lifts and Local--Global Separation}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Which finite sets of requirements can a single witness meet, and
how many witnesses suffice to cover all sets of a given size?
We realize every finite simplicial complex on a nonempty vertex set
as the family of feasible sets in three models. Two use marked rank
equalities with a fixed feasible background, for ordinary matroids
and for $q$-matroids. The third uses elements avoided by primary
ideals containing a radical ideal. The number of points in the rank models
is linear in the combined size of the vertex and minimal-nonface lists.
For $q=p^a$ we compare ordinary witnesses in characteristic $p$ with
scalar representations over finite extensions of $\F_q$. The attainable
coordinate patterns coincide. Passing from all subsets to all subspaces
preserves both the integral width and the fractional width at each order.
For a nonzero finitely generated module over a Noetherian ring,
the nerve of the closed sets defined by its associated primes
determines the worst cost over finite restrictions. Globally, even for finite measures on primary submodules,
the minimum cost of covering singletons equals the number of associated
primes. When there are at least two, no such measure covers every
pair. For affine algebras over an algebraically closed field we compute
the exponential growth rate of the first-order gap under tensor powers.
\end{abstract}

\noindent\textbf{Keywords.} Transfer complex, rank interpolation,
$q$-matroid, primary submodule, fractional cover.\\
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 05B35, 13C05. Secondary 05C65, 13A15.

\section{Introduction}\label{sec:intro}

Suppose that a matrix must preserve the total rank and every independent set of a
matroid. On which subsets can it also give exactly the prescribed
rank? Now consider a different problem. Given a proper ideal $I$, which
elements outside $I$ can be kept out of a single primary ideal
containing $I$? In both questions a witness has to meet a fixed
requirement before we test it. The finite sets of requirements met by at least one
witness form a simplicial complex.

Two questions guide the paper. How much structure does the choice of
witness impose on this complex? And how much does the complex tell us
about the number of witnesses we need? For a finite test language the
second question has a simple answer. Each facet can be passed in full,
so covering by witnesses is equivalent to covering by facets. The
following example shows what can change in an infinite language.

\begin{example}\label{ex:lead}
Let $k$ be a field and $R=k[x,y]/(xy)$. Every finite list of nonzero
elements survives in some $R/(x,y)^n$: take $n$ larger than all the
degrees occurring in representatives of the list. The ideal $(x,y)^n$
is primary. Yet no finite family of primary ideals can preserve all
pairs. The radical of each member contains $x$ or $y$, so for large
enough $n$ every member contains $x^n$ or $y^n$. The pair
$\{x^n,y^n\}$ defeats the whole family. For singletons, the two ideals
$(x)$ and $(y)$ suffice.
\end{example}

\subsection{Main results}
A \emph{label} is one requirement, such as a rank equality on a
specified subset. A \emph{test} is a finite set of labels. A witness
passes the test if it meets every requirement in it. The least size
of a test that no witness passes is the \emph{obstruction depth}.
The \emph{width of order $d$} is the minimum size of a fixed family
of witnesses such that each test of size at most $d$ is passed by
some member of the family. Fractional width allows weights.
We give the precise conventions in Section~\ref{sec:definitions}.

\begin{theorem}[Common realization]\label{thm:common}
Let $\cK$ be a finite simplicial complex on a nonempty vertex set $J$,
with $\{v\}\in\cK$ for all $v\in J$ and minimal nonfaces $\HH$.
In each of the following models there are distinct marked labels
indexed by $J$ such that for every $S\subseteq J$,
\[
 S\in\cK\quad\Longleftrightarrow\quad
 \text{one admissible witness passes all the labels indexed by }S.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item Over any infinite field, the witnesses are linear matroids
dominating a fixed matroid of the same total rank. The labels require
rank equality on specified subsets, subject to a feasible background
of rank equalities.
\item For every prime power $q$, the same statement holds for scalar
representations of $q$-matroids over finite extensions of $\F_q$,
with coordinate tests and coordinate background.
\item Over any field, the witnesses are primary ideals of a polynomial
ring containing a fixed radical ideal $I$. Each label requires avoidance
of a specified element outside $I$. No additional conditions are needed.
\end{enumerate}
The three models have identical marked integral and fractional widths
at every order. In \textup{(i)} and \textup{(ii)} the number of points
or coordinate dimensions is at most
\[
  1+|J|+\sum_{e\in\HH}(6b_e-4),\qquad
       b_e=\max\{2,\lfloor |e|/2\rfloor\}.
\]
\end{theorem}

The rank construction uses one obstruction per minimal nonface.
We can impose all background conditions with
$O(1+\log(1+|\HH|))$ equalities (Section~\ref{sec:blocks}).
The universality statement concerns the marked part of a link. It
makes no universality claim for the entire unconditioned complex.

Theorem~\ref{thm:exact} gives the reason the two rank models agree.
Coordinate restriction and lifting preserve the entire family of
attainable coordinate patterns. When all subspaces are included, a
single choice of a minimizing coordinate set for each subspace still
preserves all widths. The distinction between these assertions matters
even in rank one.

For primary submodules, Theorems~\ref{thm:nerve} and~\ref{thm:global}
give separate formulas for the supremum over finite fragments and
for the full language.
The finite-fragment widths depend on which associated primes lie
together under a maximal ideal. The global widths depend only on their number. We complete
Theorem~\ref{thm:common} in Section~\ref{sec:ideals} and calculate the
growth of the gap under tensor powers in Section~\ref{sec:powers}.

\subsection{Relation to earlier work}
The complex of jointly feasible tests is the Dowker complex of the
relation between labels and witnesses \cite{dowker}. Any finite
complex can be obtained from an unrestricted relation by using its
facets as witnesses. Theorem~\ref{thm:common} imposes algebraic
conditions on the witnesses in each of the three models.

Every finite independence system is an intersection of matroids
\cite[Lemma~2.2]{kou}. In our rank problem a single target must work
for all tests, and the witnesses must dominate it on every subset.
We use the natural matroid of an integer polymatroid \cite{bonin}
and Rado's theorem \cite{rado}. The obstruction in Section~\ref{sec:blocks}
violates a linear rank inequality of Dougherty, Freiling and Zeger
\cite[Theorem~7]{dfz}. Their proof also gives rank vectors admitting
one-entry changes. We use a symmetric table to make each of
$2b+1$ specified equalities separately dispensable under domination.
For related nonrepresentability arguments by relaxation see
\cite[Section~4]{mayhew}. We follow \cite{oxley} for matroid terminology.

Gluesing-Luerssen and Jany \cite[Theorem~4.4]{glj} study restriction to
a basis. Alfarano and Byrne \cite{ab} give the cyclic-flat rank formula
for $q$-matroids. Fulcher \cite[Lemma~3.3]{fulcher} identifies the
coordinate cyclic-flat correspondence. The characteristic-compatible
representability criterion and the diagonal specialization argument
are due to the Bolzano team \cite[Theorems~1 and~13]{bolzano}.
We refine the degree bound by removing forced monomial factors
before specializing. We then compare the tests passed by each dominating
witness while keeping the background fixed.

Finite avoidance by primary submodules uses standard commutative
algebra \cite{eis}. Finocchiaro and Spirito \cite[Proposition~5.3]{fs}
study constructible closure of primary ideals. The depth formula
also has a graph interpretation via Anderson and Badawi \cite{anderson}.
For geometric realization of complexes, see Koll\'ar \cite{kollar}
and, specifically for nerves of affine subspaces, Limonchenko, Monin
and Khovanskii \cite[Theorem~4.4]{lmk}. Our construction is indexed
by minimal nonfaces and realizes the nerve by primary avoidance over
any field. In the tensor calculation, the associated-prime formula
comes from H\`a, Nguyen, Trung and Trung \cite[Corollary~2.8(i)]{ha},
and the general covering rate for products is classical
\cite{mp,ppu}. We identify the relevant incidence matrix for each
test order and compare its covering cost with that of actual primary
witnesses.

\section{Tests and covers}\label{sec:definitions}

Let $J$ be a set of labels. Each admissible witness passes a set
$O\subseteq J$ of individual requirements. Denote the family of these
sets by $\W$. A test is a finite $T\subseteq J$, and $O$ passes it if
$T\subseteq O$. Define
\[
 \cx(\W)=\{T\subseteq J:T\text{ finite},\ T\subseteq O
                         \text{ for some } O\in\W\},\qquad
 \delta=\min\{|T|:T\subseteq J\text{ finite},\ T\notin\cx(\W)\}.
\]
We call $\cx(\W)$ the \emph{transfer complex}. We take
$\min\varnothing=\infty$, so $\delta=\infty$ if every finite test is
passed. If $\W=\varnothing$, even the empty test fails and $\delta=0$. A feasible finite background $\B$ consists of
requirements imposed before testing. Keeping only witnesses that pass
$\B$ and then restricting to disjoint marked labels takes the induced
subcomplex of the link of $\B$ on those labels.

For $d\ge1$, write $\cT_d(J)=\{T\subseteq J:|T|\le d\}$. The integral
width $w_d$ is the least size of a finite $\mathcal U\subseteq\W$
such that for every $T\in\cT_d(J)$ some $O\in\mathcal U$ contains $T$. The fractional width $w_d^*$ is the infimum of
$\sum_{O\in\W}\lambda_O$ over nonnegative, finitely supported weights
such that
\begin{equation}\label{eq:cover}
              \sum_{O\supseteq T}\lambda_O\ge1
                    \qquad(T\in\cT_d(J)).
\end{equation}
Both conventions include the empty test and give infinity in the
infeasible case. We use $\bw_d,\bw_d^*$ for the suprema of the
corresponding widths over finite restrictions $F\subseteq J$.
Explicitly, with $\W|_F=\{O\cap F:O\in\W\}$,
\[
 \bw_d=\sup_{F\subseteq J,\ F\ {\rm finite}}w_d(\W|_F),
 \qquad
 \bw_d^*=\sup_{F\subseteq J,\ F\ {\rm finite}}w_d^*(\W|_F).
\]
Admissibility stays fixed, but the chosen cover can depend on $F$.

For a complex $\cK$ on a finite label set, write $C_d(\cK),C_d^*(\cK)$
for the same two covering problems with its facets as the available
sets. All tests of size at most $d$ occur, including nonfaces.

\begin{lemma}\label{lem:facet}
On finite $J$ the widths of $\W$ are $C_d(\cx(\W))$ and
$C_d^*(\cx(\W))$. They are finite precisely when $d<\delta$.
\end{lemma}
\begin{proof}
Each facet is passed by a witness whose success set must equal the
facet. Conversely, moving the weight of a witness to any facet
containing its success set preserves all inequalities. A nonface
prevents coverage, and otherwise the family of all facets suffices.
\end{proof}

\begin{proposition}[Finite restrictions and closure]\label{prop:closure}
Give $2^J$ the product topology with discrete factors, and let
$D=\overline{\W}$. Then $\bw_d=w_d(D)$ and
\begin{equation}\label{eq:measure}
 \bw_d^*=\inf_\mu\{\mu(D):\mu(\{O\in D:T\subseteq O\})\ge1
                     \text{ for all }T\in\cT_d(J)\},
\end{equation}
where $\mu$ ranges over finite positive regular Borel measures. A
finite value on the right is attained.
\end{proposition}
\begin{proof}
Every point of $D$ agrees with some member of $\W$ on any given
finite restriction. Thus a cover on $D$ gives a cover there, by
grouping a measure according to its finitely many patterns. Conversely,
if $\bw_d=m<\infty$, each test defines a closed condition on the
compact space $D^m$ requiring some coordinate to pass it. Finite sets
of conditions hold simultaneously by taking the union of their labels.
Compactness gives a common solution.

If $\bw_d^*=c<\infty$, use the weak-star compact set of positive
measures of mass at most $c$ on $D$ (Riesz representation and
Banach--Alaoglu). Each required cylinder is clopen, so its indicator
is continuous. Finitely many constraints are met by an optimal finite
cover on their union of labels, placing the weights on representatives
in $\W$. The same compactness argument proves the assertion.
\end{proof}

The measure in \eqref{eq:measure} lives on the closure. The argument
does not guarantee finite support. In Section~\ref{sec:primary} a finite family of
maximal points in the closure suffices, but those points need not
correspond to primary submodules.

\section{Realizing a complex by rank equalities}\label{sec:blocks}

Fix a matroid $M$ with rank function $r_M$ on a finite set $E$.
A witness over $K$ is a matrix with columns indexed by $E$ and column rank
function $g$ satisfying
\begin{equation}\label{eq:dom}
  g(E)=r_M(E),\qquad g(Y)\ge r_M(Y)\quad(Y\subseteq E).
\end{equation}
The label $Y$ is passed when $g(Y)=r_M(Y)$. The inequalities are
equivalent to preserving all independent sets: a basis of each
restriction then supplies the lower bound on its rank. This applies
even to unmarked subsets.

\subsection{One obstruction with many indispensable equalities}

Write $[b]=\{1,\ldots,b\}$. For $b\ge2$ use block names $A,B,X_1,\ldots,X_b$. Take
disjoint point blocks of sizes $2b-2,2b-2,2,\ldots,2$, respectively.
Write $D_S$ for the union of the blocks named in $S$, abbreviating
$\{A,B\}$ by $AB$, and similarly for other sets of names.
If $S$ uses $s$ of $A,B$ and $t$ of the $X_i$, put
\begin{equation}\label{eq:table}
 h(0,t)=2t,\qquad h(1,t)=2b-2+t,\qquad
 h(2,t)=3b-3+\mathbf1_{\{t>0\}} .
\end{equation}
We use $h(S)$ for this value. Adding an $X_i$ has increments
$2,1,\mathbf1_{\{t=0\}}$ as $s$ increases. Adding a large block
has increments $2b-2-t$ and $b-1-t+\mathbf1_{\{t>0\}}$ as $s$
increases. Each is nonnegative and decreases weakly in both counts.
Thus $h$ is an integer polymatroid.

Its natural matroid $M_b$ \cite[Section~2]{bonin} has rank
\begin{equation}\label{eq:natural}
              r_b(Y)=\min_S\{h(S)+|Y\setminus D_S|\}.
\end{equation}
Indeed the expression is normalized, increasing and at most $|Y|$.
For two point sets, take minimizing $S,T$ and use $S\cap T,S\cup T$
for the intersection and union. Submodularity follows from that of
$h$ and the corresponding inequality for the two counts of uncovered
points, checked one point at a time. Also $r_b(D_S)=h(S)$, since
$h(S)\le h(T)+\sum_{i\in S\setminus T}h(\{i\})$ for every $T$.
In particular $M_b$ has $6b-4$ points and rank $3b-2$.

If $Y$ meets $A,B$ in $\alpha,\beta$ points and the $X_i$ in $x_i$
points, minimization at each of $s=0,1,2$ gives
\begin{align}\label{eq:closed}
r_b(Y)=\min\big\{&|Y|,\ 2b-2+\min(\alpha,\beta)+|\{i:x_i>0\}|,\nonumber\\
               &3b-3+\textstyle\sum_i x_i,\ 3b-2\big\}.
\end{align}
For $s=1$ one pays one for each occupied small block, either by
including it or by leaving one point outside. For $s=2$ it suffices
to include no small blocks or to include them all.

\begin{lemma}[One omitted equality]\label{lem:block}
Over any infinite field the following $2b+1$ equalities are jointly
impossible for a witness for $M_b$, and every proper subfamily is
possible:
\[
             D_{AB},\qquad D_{AX_i},\quad D_{BX_i}
                    \quad(1\le i\le b).
\]
Here a displayed set stands for its rank equality.
\end{lemma}
\begin{proof}
Write $A,B,X_i$ also for the spans of the respective columns. Their
dimensions are forced by the block sizes and domination. The $X_i$
form a direct sum by $h(0,b)=2b$. If every equality holds, then
$\dim(A\cap B)=b-1$ and $X_i$ meets each of $A,B$ in a line.
Since $A+B+X_i$ has full dimension $3b-2$ and $\dim(A+B)=3b-3$,
the two lines coincide. The resulting $b$ independent lines in
$A\cap B$ give a contradiction.

We next prescribe subspaces whose dimensions on all unions dominate
\eqref{eq:table}. To omit $D_{AB}$, take a direct sum $C\oplus L\oplus Z$
of dimensions $b-2,b,b$, and bases $(l_i),(z_i)$ of $L,Z$. Set
\[
     A=C+L,\qquad B=C+Z,\qquad X_i=\Span(l_i,z_i).
\]
Only the dimension for $AB$ increases, by one.

To omit $D_{AX_i}$, fix $j\ne i$ and take
$C\oplus L\oplus Z\oplus Kv$, the first three summands of dimension
$b-1$, with bases $(c_h),(l_h),(z_h)$ indexed by $h\ne i$. Put
\[
\begin{split}
  &A=C+L,\quad B=C+Z,\quad y_i=v,\quad y_h=v+l_h+z_h\quad(h\ne i),\\
  &X_i=\Span(z_j,y_i),\qquad X_h=\Span(c_h,y_h)\quad(h\ne i).
\end{split}
\]
The $y_h$ for all $h$ are independent modulo $B$. The remaining
vectors $z_j$ and $c_h$ are independent in $B$, so the $X_h$ form
a direct sum and every union with $B$ alone has the desired dimension.
Modulo $A$ the $y_h$ are again independent, and $z_j=y_j-y_i$
there. For $X_U=\{X_h:h\in U\}$ the dimension on $AX_U$ rises by
one exactly when $i\in U$ and $j\notin U$. Every $X_h$ completes
$A+B$ to the ambient space. This proves the required inequalities
for all block unions. Interchanging $A,B$ treats $D_{BX_i}$.

It remains to choose the point columns simultaneously. For each
independent point set $Y$ of $M_b$ and $Y'\subseteq Y$, let $S$ name
the blocks met by $Y'$. Their subspaces span at least
$h(S)=r_b(D_S)\ge|Y'|$ dimensions. Rado's theorem \cite{rado} supplies
independent representatives for the positions of $Y$ from their
assigned subspaces. Thus some minor for $Y$ is a nonzero polynomial
in the coefficients of the point columns in fixed subspace bases.
The product of one such minor for every nonempty independent $Y$
is nonzero. Since $K$ is infinite, one choice preserves them all.
This gives domination on all subsets, and the prescribed subspaces
give the matching upper bounds on the required unions.
\end{proof}

For $b=2$ these are the five circuit-hyperplanes of the V\'amos
matroid. The minimality assertion concerns this list alone. It does
not compute the depth of the full rank language.

\paragraph{Comparison with a known rank inequality.}
Write $I_h(U;W)=h(U)+h(W)-h(U\cup W)$. Inequality (64) of
\cite[Theorem~7]{dfz} for linear ranks is
\[
 (b-1)I_h(A;B)+h(X_{[b]})\le
               \sum_{i=1}^b I_h(AX_i;BX_i).
\]
Our table gives $b^2+1$ on the left and $b^2$ on the right.
All terms in this violation would be forced by domination, block
sizes, total rank and the displayed equalities of Lemma~\ref{lem:block}.
For $b>2$ the two large blocks in the rank vector of
\cite[proof of Theorem~7]{dfz} have different ranks. In our symmetric
arrangement either side can release a chosen equality. Other,
unmarked ranks may increase as well.

\subsection{Assembly and the number of background tests}

\begin{proof}[Proof of Theorem~\ref{thm:common}\textup{(i)}]
For each $e\in\HH$ take a separate copy of $M_{b_e}$.
Assign $|e|$ of the equalities of Lemma~\ref{lem:block} bijectively
to the vertices of $e$, writing $H_{e,v}$ for the assigned point set.
There are enough equalities and at most three left over. Require all
remaining ones as local background. Any proper subset of the assigned
equalities is then possible and the full set is impossible.

Take the direct sum of these matroids and a free matroid on points
$\{p_v:v\in J\}\cup\{p_0\}$. Denote the summand ground sets by $E_i$.
First impose equality on each $E_i$. The dimensions of the summand
spans now add up to the total rank, so the spans form a direct sum.
In particular the rank excess on any union of sets from distinct
summands is the sum of their nonnegative excesses. Use the marked sets
\begin{equation}\label{eq:marks}
                A_v=\{p_v\}\cup\bigcup_{e\ni v} H_{e,v}.
\end{equation}
They are distinct, and $p_0$ keeps their ranks below total rank.
A marked equality holds precisely when all its local equalities hold.
Thus one cannot select all vertices of any $e\in\HH$. If the selected
vertices contain no member of $\HH$, the lemma supplies a witness
meeting the local background and all selected equalities in each
summand. Take their direct sum. This also proves feasibility of the
background, including when $\HH$ is empty.

We compress the background in two steps. Write $h=|\HH|$ and set
\[
 s(0)=0,\quad s(1)=1,\qquad
 s(h)=\min\{j:\tbinom{j}{\lfloor j/2\rfloor}\ge h\}\quad(h\ge2).
\]
The free summand already has the correct rank by domination.
For $h=1$ impose equality on the sole nonfree summand. For $h\ge2$
use a completely separating system \cite{spencer}. Give the $h$
nonfree summands distinct subsets $I_i$ of $[s(h)]$ of size
$\lfloor s(h)/2\rfloor$. For each $u\in[s(h)]$ impose equality on
$\bigcup_{i:u\in I_i}E_i$. The target rank is modular on unions of
summands. The excess of a dominating witness is nonnegative and
submodular there, so its zeros are closed under intersection and
union. Intersecting the imposed unions for $u\in I_i$ recovers $E_i$
by incomparability. Thus $s(h)$ equalities force directness.

Now combine the first local background set of each nonfree summand
into a single union, then the second, and so on, skipping missing
entries. By additivity of the excess, these at most three equalities
recover every local background condition. The bound
$\binom{j}{\lfloor j/2\rfloor}\ge2^j/(j+1)$ gives the claimed
logarithmic order. Counting the points gives the stated size.
\end{proof}

In the rank models alone, singleton nonfaces can also be allowed,
using at most $s(h)+4$ background equalities. In the primary model
every nonzero element can survive in some primary quotient.

\begin{proposition}[Cost of forcing the direct sum]\label{prop:separate}
Over any infinite field, for the ordinary target above, the minimum number of
feasible background equalities forcing the summand spans to form a
direct sum is $s(h)$. The equalities may use arbitrary point subsets.
\end{proposition}
\begin{proof}
The preceding construction gives the upper bound. For a feasible
background $T_1,\ldots,T_\ell$ forcing directness, fix a witness with
columns $v_e$. In each nonfree summand $E_i$ choose a point $e_i$
whose deletion preserves its span. This is possible because the
spans are direct and hence have their target ranks, each strictly
smaller than the block size. Domination ensures $v_{e_i}\ne0$.
Write $J_i=\{u:e_i\in T_u\}$.

If $J_i\subseteq J_j$ for distinct nonfree summands, replace
$v_{e_i}$ by $v_{e_i}+v_{e_j}$. Any background set containing $e_i$
also contains $e_j$, so all background ranks and total rank remain
unchanged. Every target-independent set stays independent. Indeed,
project any relation to the original span of $E_i$ along all other
summands. The coefficients in $E_i$ must vanish, and the remaining
columns are unchanged and independent. This proves domination.
But the span of $E_i$ now contains the nonzero $v_{e_j}$, contradicting
directness.

Thus the $J_i$ form an antichain. A uniformly random permutation of
$[\ell]$ has at most one of them as an initial segment, so
$\sum_i\binom{\ell}{|J_i|}^{-1}\le1$. This implies $\ell\ge s(h)$ for
$h\ge2$. If $h=1$ and $\ell=0$, the same column change using the
free point $p_0$ gives a contradiction. The case $h=0$ is immediate.
\end{proof}
This lower bound is specific to forcing directness in this target.
It imposes no lower bound on other ways of realizing the complex.

\section{Exact transfer to coordinate subspaces}\label{sec:lift}

Fix $q=p^a$ with $p$ prime, put $V=\F_q^E$ and write $V_A$ for
the coordinate space on $A\subseteq E$. A $q$-matroid rank $Q$ is
an increasing, integer-valued function of subspaces with
$0\le Q(X)\le\dim X$ and
$Q(X+Y)+Q(X\cap Y)\le Q(X)+Q(Y)$. In particular
$Q(X)-Q(Y)\le\dim X-\dim Y$ for $Y\subseteq X$, by adding lines.
Its coordinate restriction $R(Q)(A)=Q(V_A)$ is a matroid rank.
A scalar representation has the form
\[
                     Q(X)=\rank_{\F_{q^m}}(G Y_X),
\]
where $G$ is over $\F_{q^m}$ and the columns of $Y_X$ are an
$\F_q$-basis of $X$. We allow $m$ to vary. Domination, equality of
total rank and exact tests are as in \eqref{eq:dom}, now on subspaces.

\begin{lemma}[Largest extension]\label{lem:adj}
For an ordinary matroid $M$ on $E$ define
\begin{equation}\label{eq:lift}
 \lift r_M(X)=\min_{A\subseteq E}
      \{r_M(A)+\dim X-\dim(X\cap V_A)\}.
\end{equation}
This is a $q$-matroid rank with $R(\lift r_M)=r_M$, and
\[
                   R(Q)\le r_M\quad\Longleftrightarrow\quad
                   Q\le\lift r_M .
\]
\end{lemma}
\begin{proof}
Each term in the minimum is increasing in $X$ since the difference
of dimensions is a projection rank. The empty set gives the upper
bound $\dim X$. To check submodularity choose minimizers $A,B$ for
$X,Y$. The sum of $X\cap V_A$ and $Y\cap V_B$ lies in
$(X+Y)\cap V_{A\cup B}$ and their intersection is
$(X\cap Y)\cap V_{A\cap B}$. Use the dimension formula and
submodularity of $r_M$, testing $A\cup B,A\cap B$ on the sum and
intersection. On $V_T$, the minimum of $r_M(A)+|T\setminus A|$ is
$r_M(T)$. Finally,
\[
     Q(X)\le Q(V_A)+\dim X-\dim(X\cap V_A)
\]
by the increment bound. Minimizing proves one implication and
restricting proves the other.
\end{proof}

\subsection{A simultaneous specialization bound}

Write \(\genfrac{[}{]}{0pt}{}{n}{r}_q\) for the number of $r$-subspaces in $\F_q^n$,
with out-of-range entries zero. We use the lifting argument of
\cite{bolzano}, counting only the factors in which a given diagonal
variable can affect nonvanishing.

\begin{proposition}\label{prop:grid}
Suppose $M$ has rank $1\le r\le n=|E|$ and a representation over
$\F_{q^b}$. Its lift is scalar-representable over $\F_{q^m}$ whenever
$b\mid m$ and
\begin{equation}\label{eq:grid}
 q^m-1>D_{n,r}:=\genfrac{[}{]}{0pt}{}{n}{r}_q-\genfrac{[}{]}{0pt}{}{n-1}{r}_q-\genfrac{[}{]}{0pt}{}{n-1}{r-1}_q.
\end{equation}
For every ordinary matroid $M$, its lift is scalar-representable over
some finite extension of $\F_q$ if and only if $M$ is representable
over a field of characteristic $p$. Rank zero needs no extension.
\end{proposition}

\begin{proof}
Let $G$ be an $r$-row representation and $z=(z_i)_{i\in E}$
indeterminates. For each $r$-space $X$ with $\lift r_M(X)=r$, consider
\[
 f_X(z)=\det(G\diag(z)Y_X)=
 \sum_{|I|=r}\det G_{*,I}\det (Y_X)_{I,*}\prod_{i\in I}z_i.
\]
The largest common independent set for the column matroid of $G$ and
the row matroid of $Y_X$, both on $E$, has size
\[
  \min_{A\subseteq E}\{r_M(A)+\rank (Y_X)_{E\setminus A,*}\}
  =\lift r_M(X)=r
\]
by matroid intersection \cite{edmonds} and coordinate projection.
Thus a coefficient is nonzero, and different $I$ give different
monomials.

Remove the common monomial factor from each $f_X$. For a fixed $i$,
the polynomial already omits $z_i$ when $X\subseteq V_{E\setminus\{i\}}$.
When $e_i\in X$, every nonzero term contains $z_i$ since deleting
row $i$ loses rank. After division $z_i$ again disappears. These
disjoint classes among all $r$-spaces have respective sizes
\(\genfrac{[}{]}{0pt}{}{n-1}{r}_q\) and \(\genfrac{[}{]}{0pt}{}{n-1}{r-1}_q\).
Only the remaining $r$-spaces can contribute to the degree in $z_i$,
each by at most one since the minors are multiaffine. Thus the
nonzero product after division has individual degrees at most $D_{n,r}$.
By induction on the number of variables, a nonzero polynomial with
individual degrees less than the grid sizes cannot vanish on the
whole grid. Apply this on $(\F_{q^m}^{\times})^n$.

The resulting matrix has rank $r$ on every basis space of the lift.
Each $X$ contains an independent subspace of dimension $\lift r_M(X)$
which extends to a basis space: add lines increasing rank, first in
$X$ and then in $V$. If no line increases rank, submodularity prevents
any sum of those lines from increasing it. Hence the resulting rank
dominates $\lift r_M$. Diagonal scaling preserves the coordinate
restriction, so Lemma~\ref{lem:adj} gives equality.

Finally the vanishing and nonvanishing of the maximal minors of an
$r$-row representation determine its bases. A solution over any field
of characteristic $p$ gives one over $\overline{\F}_p$ by the weak
Nullstellensatz, encoding nonzero minors by inverse variables. The
finitely many entries belong to some finite extension of $\F_q$.
Restriction proves necessity, and the zero matrix treats rank zero.
\end{proof}

For $r=1$ we have $D_{n,1}=q^{n-1}-1$, so the numerical inequality
\eqref{eq:grid} reduces to $m\ge n$. This is
necessary in the uniform rank-one example: every nonzero vector must
have nonzero image under a linear map $\F_q^n\to\F_{q^m}$. We only
use the general bound as a sufficient condition.

\subsection{Patterns and widths}

\begin{theorem}[Exact coordinate transfer]\label{thm:exact}
Fix $M$, a family $\B$ of coordinate requirements indexed by subsets
of $E$, and any marked family of subsets. Compare ordinary witnesses
over fields of characteristic $p$ with scalar witnesses for $\lift r_M$
over finite extensions of $\F_q$, imposing $\B$ on both sides.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Under $A\mapsto V_A$, the attainable sets of passed marks agree
exactly. Thus the marked complexes, depths and both widths agree.
\item With the same background, the depth and the two widths at
every order agree also for the full languages of all subsets and of
all subspaces, respectively.
\end{enumerate}
A single finite extension suffices to realize every attainable
coordinate pattern, with a possibly different matrix for each one.
\end{theorem}
\begin{proof}
Restrict a scalar witness to coordinates. Its rank is represented by
the same matrix and dominates $r_M$. Conversely let $N$ be any
ordinary witness. Formula \eqref{eq:lift} gives
$\lift r_N\ge\lift r_M$ and Proposition~\ref{prop:grid} realizes
$\lift r_N$. Its coordinate restriction is $r_N$, so both directions
preserve every coordinate equality and inequality. There are finitely
many ordinary ranks on $E$. Taking a common multiple of the required
extension degrees handles all of them.

For each subspace $X$ choose one minimizer $A(X)$ in
\eqref{eq:lift} for the \emph{target}. For every dominating $Q$,
\begin{equation}\label{eq:redirect}
 Q(V_{A(X)})=r_M(A(X))
 \quad\Longrightarrow\quad
 Q(X)\le r_M(A(X))+\dim X-\dim(X\cap V_{A(X)})=\lift r_M(X).
\end{equation}
Domination makes this an equality. Replace the labels of any subspace
test by their chosen minimizers. Its size cannot increase. A cover
of the coordinate tests therefore covers all subspace tests with
the same weights. The reverse bound follows by restriction. Every failed coordinate test is also a failed subspace test. A failed
subspace test maps to a failed coordinate test, by contraposition of
\eqref{eq:redirect}, with no increase in size. This proves equality of
depths, including the empty-test case.
\end{proof}

\begin{corollary}\label{cor:cyclic}
The interpolation complexes on cyclic flats agree under the coordinate
map, with any fixed coordinate background.
\end{corollary}
\begin{proof}
A flat is a subobject whose rank increases on every strict extension.
It is cyclic if deleting one point in the ordinary case, or passing to
any codimension-one subspace in the subspace case, preserves its rank.
We verify the correspondence of \cite[Lemma~3.3]{fulcher} for
\eqref{eq:lift}. If $X$ is a cyclic flat with minimizer $A$, then
$X\subseteq V_A$: otherwise a hyperplane of $X$ containing $X\cap V_A$
has smaller rank. Flatness gives $X=V_A$. Restriction shows that $A$
is a cyclic flat.

Conversely, for a cyclic flat $Z$ of $M$ and $A$ missing a point
$i\in Z$, we have
$r_M(Z)=r_M(Z\setminus\{i\})\le r_M(A)+|Z\setminus A|-1$.
Thus the term for $A$ in \eqref{eq:lift} exceeds $r_M(Z)$ at $V_Z$,
and drops by at most one on any hyperplane of $V_Z$. For $A\supseteq Z$
the term is at least $r_M(Z)$ everywhere and strictly larger on strict
extensions of $V_Z$, by flatness if $A\ne Z$ and by dimension if $A=Z$.
This proves that $V_Z$ is a cyclic flat. Apply Theorem~\ref{thm:exact}(a).
\end{proof}

\begin{example}[A noncoordinate equality]\label{ex:oblique}
Take two loops followed by one nonloop. The rank of the lift is zero
precisely on the subspaces of $V_{\{1,2\}}$. The row $(1,-1,t)$ with
$t\in\F_{q^2}\setminus\F_q$ dominates it, and is exact on the line
$\langle e_1+e_2\rangle$. Its coordinate restriction is uniform of
rank one, whose lift has rank one on that line. Hence restriction
followed by lifting can lose an equality on a noncoordinate subspace.
Part~(b) compares costs without asserting a bijection of full patterns.
In particular the argument needs coordinate background conditions:
lifting the restriction could discard a required equality on this line.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:common}\textup{(ii)}]
Use the construction of part~(i) over $\overline{\F}_p$. The descent
argument in Proposition~\ref{prop:grid} identifies the ordinary ranks
there with all characteristic-$p$ ranks. Apply
Theorem~\ref{thm:exact}(a) to the constructed marks and background.
\end{proof}

\section{Primary witnesses and finite fragments}\label{sec:primary}

Let $R$ be a commutative Noetherian ring with identity, $E$ a
finitely generated $R$-module, and $N\subsetneq E$ a submodule.
In the language of membership, the witnesses are primary submodules
containing $N$. Pass to $M=E/N\ne0$. A proper submodule $Q$ of $M$
is $\mathfrak p$-primary if $\Ass_R(M/Q)=\{\mathfrak p\}$.
Equivalently, every element outside $\mathfrak p$ acts injectively on
$M/Q$, and every element of $\mathfrak p=\sqrt{\Ann_R(M/Q)}$ acts
nilpotently. A witness $Q$ passes exactly the set $O_Q=M\setminus Q$
of labels in $J=M\setminus\{0\}$. Every nonzero coset is one label, since elements of $E$ in the same
coset have identical membership in all admissible submodules. We use the standard support and decomposition facts
for finite modules \cite{eis}.

\begin{lemma}[Finite avoidance]\label{lem:avoid}
A finite $T\subseteq J$ is passed by one primary witness if and only if
\begin{equation}\label{eq:ann}
      \sum_{x\in T}\Ann_R(x)\ne R,
   \qquad\text{equivalently}\qquad
      \bigcap_{x\in T}\Supp_R(Rx)\ne\varnothing .
\end{equation}
\end{lemma}
\begin{proof}
If $Q$ avoids $x$ then $\Ann_R(x)\subseteq\mathfrak p$ by injectivity
outside the associated prime of $M/Q$. Conversely, choose a maximal
ideal $\mathfrak m$ containing the sum. Each $x/1$ is nonzero in
$M_{\mathfrak m}$ since no element outside $\mathfrak m$ kills $x$.
By Krull intersection,
$\bigcap_{n\ge1}\mathfrak m^n M_{\mathfrak m}=0$. For sufficiently
large $n$ the inverse image
\begin{equation}\label{eq:deep}
 Q(\mathfrak m,n)=
      \{y\in M:y/1\in\mathfrak m^n M_{\mathfrak m}\}
\end{equation}
avoids the entire finite list. For a nonempty list the quotient is
nonzero and killed by $\mathfrak m^n$. Elements outside $\mathfrak m$
are units modulo $\mathfrak m^n$ and those inside act nilpotently.
Hence $Q(\mathfrak m,n)$ is primary. The empty test is
passed by applying the construction to any one nonzero element.
Finally $\Supp_R(Rx)=V(\Ann_R(x))$ proves the equivalence.
\end{proof}

Let $\cP=\Ass_R M$ and $a=|\cP|$. The set $\cP$ is finite and
nonempty. Define its intersection nerve by
\begin{equation}\label{eq:nerve}
 \cN=\big\{S\subseteq\cP:\textstyle\sum_{\mathfrak p\in S}
                        \mathfrak p\ne R\big\}.
\end{equation}
Thus its faces are the collections of primes contained in a common
maximal ideal. For $x\ne0$, the set of primes $L(x)=\Ass_R(Rx)$ is
a nonempty subset of $\cP$, and
\[
 \Supp_R(Rx)=\bigcup_{\mathfrak p\in L(x)}V(\mathfrak p).
\]
For each $\mathfrak p\in\cP$ fix $u_{\mathfrak p}$ with
$\Ann_R(u_{\mathfrak p})=\mathfrak p$. Then
$L(u_{\mathfrak p})=\{\mathfrak p\}$.

\begin{theorem}[Nerve formula]\label{thm:nerve}
For each facet $H$ of $\cN$ put $O_H=\{x\in J:L(x)\cap H\ne\varnothing\}$.
These are precisely the maximal members, under inclusion, of the
product closure of the primary success sets. In particular
\begin{equation}\label{eq:fragment}
 \delta=\min_{S\notin\cN,\ S\subseteq\cP}|S|,\qquad
 \bw_d=C_d(\cN),\qquad \bw_d^*=C_d^*(\cN).
\end{equation}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:avoid} a finite test is feasible exactly when
it is contained in some $O_H$. Indeed, a maximal ideal common to the
supports contains at least one prime from each $L(x)$, and those
primes extend to a facet. Conversely each facet lies under a maximal
ideal common to all these supports.

Choose a maximal ideal $\mathfrak m_H$ above $H$. The associated
primes contained in it are exactly $H$ by maximality of the face.
Thus $O_H$ consists of the elements remaining nonzero on localization
at $\mathfrak m_H$. The success sets of \eqref{eq:deep} for this
maximal ideal increase to $O_H$ by Krull intersection and are primary
success sets for all sufficiently large $n$. Therefore $O_H$ belongs
to the closure. If a member of the closure were contained in no $O_H$,
choose one of its elements outside each $O_H$. The resulting finite
test would be infeasible yet passed by a member of the closure, which
is impossible on a finite cylinder. The elements $u_{\mathfrak p}$
distinguish incomparable facets, proving maximality.

A nonface of $\cN$ gives a failed test of the same size on the
$u_{\mathfrak p}$. From any failed test, choosing one prime in
each $L(x)$ gives a nonface of at most its size. This gives the depth.
The finite restriction to all $u_{\mathfrak p}$ gives the two lower
bounds on widths. For the reverse bounds, on a given finite fragment
realize each $O_H$ there by one sufficiently deep witness. For each
test choose one prime per element as above. Every facet covering
the selected primes covers the test. The same argument with weights
proves the fractional bound. In particular, the single finite
restriction $\{u_{\mathfrak p}:\mathfrak p\in\cP\}$ attains the two
suprema simultaneously at every order. When the fractional value
is finite, the minimum in \eqref{eq:measure} has a solution supported
on the finitely many $O_H$.
\end{proof}

\paragraph{A graph interpretation of the depth.}
Put $Z=\bigcup_{\mathfrak p\in\cP}\mathfrak p$. The least size of a
nonface in \eqref{eq:nerve} is exactly the least number of elements
of $Z$ generating the unit ideal: group the terms of an expression
for $1$ by the primes containing them. This number is the diameter
of the generalized total graph on $R$, in which distinct $x,y$ are
adjacent when $x+y\in Z$ \cite[Theorem~3.4]{anderson}. Indeed, $Z$
is a union of primes and if it generates $R$ it cannot be an ideal.
If it generates a proper ideal, no path from $0$ leaves that ideal,
so the diameter is infinite. The entire nerve in \eqref{eq:fragment}
carries more information than this one number.

\begin{corollary}\label{cor:dense}
In the product topology on membership vectors of submodules of $E$,
$N$ is in the closure of the primary submodules if and only if
$\sum_{\mathfrak p\in\Ass_R(E/N)}\mathfrak p\ne R$.
\end{corollary}
\begin{proof}
For necessity use a neighborhood requiring membership of a finite
generating set of $N$ and nonmembership of lifts of all
$u_{\mathfrak p}$. Sufficiency follows by applying
Lemma~\ref{lem:avoid} to the negative entries of each neighborhood
and taking the inverse image in $E$.
\end{proof}

\section{The cost of using actual primary witnesses}\label{sec:global}

The closure in Proposition~\ref{prop:closure} can change the answer.
To quantify the change, give the set of primary submodules the
$\sigma$-algebra generated by the events $\{Q:x\notin Q\}$.
A measure cover assigns mass at least one to the event that a given
test is passed, for every test of the specified order.

\begin{theorem}[Global widths]\label{thm:global}
For $a=|\Ass_R M|$, the global widths are
\begin{equation}\label{eq:full}
 w_1=w_1^*=a,\qquad
 w_d=w_d^*=
   \begin{cases}
      1 & a=1,\\
      \infty & a>1
   \end{cases}
 \qquad(d\ge2).
\end{equation}
The values remain the same if the fractional problem allows any
finite nonnegative countably additive measure on the actual primary
submodules.
\end{theorem}
\begin{proof}
Covering the singletons by finitely many primary submodules means
exactly that their intersection is zero. A minimal primary decomposition
of zero has one component for each associated prime. This gives the
upper bound $a$, and if $a=1$ then zero itself is primary. The usual
uniqueness of the associated primes already gives the matching lower
bound for integral covers. We prove the stronger measure statement.

For the lower bounds, for every ordered pair with
$\mathfrak q\not\subseteq\mathfrak p$ choose
$b_{\mathfrak p\mathfrak q}\in\mathfrak q\setminus\mathfrak p$ and put
\[
 c_{\mathfrak p}=\prod_{\mathfrak q\in\cP,\ \mathfrak q\not\subseteq\mathfrak p}
        b_{\mathfrak p\mathfrak q},\qquad
 v_{\mathfrak p}(n)=c_{\mathfrak p}^{\,n}u_{\mathfrak p}
 \quad(n\ge1).
\]
The empty product is one. Primality gives
$c_{\mathfrak p}\notin\mathfrak p$, so $v_{\mathfrak p}(n)\ne0$.
The events
\[
 A_{\mathfrak p}(n)=\{Q:v_{\mathfrak p}(n)\notin Q\}
 \quad\text{decrease to}\quad
 A_{\mathfrak p}(\infty)=\bigcap_{n\ge1}A_{\mathfrak p}(n).
\]
These limiting events are pairwise disjoint. For distinct primes,
exchange their names if necessary so that
$\mathfrak q\not\subseteq\mathfrak p$. If
$Q\in A_{\mathfrak q}(\infty)$ then $u_{\mathfrak q}\notin Q$, so
$\mathfrak q$ is contained in the associated prime of $M/Q$.
Consequently $b_{\mathfrak p\mathfrak q}$ acts nilpotently on $M/Q$.
For large $n$ we have $v_{\mathfrak p}(n)\in Q$, excluding
$Q$ from $A_{\mathfrak p}(\infty)$.

For a finite measure covering singletons, continuity from above gives
each limiting event mass at least one. The total mass is at least $a$.
For a cover of pairs with $a>1$, every
$A_{\mathfrak p}(n)\cap A_{\mathfrak q}(n)$ would have mass at least
one for two distinct primes. These events decrease to the empty set,
a contradiction. This includes finite weighted covers and completes
the proof.
\end{proof}

\begin{example}[Nested primes]\label{ex:nested}
Take $R=k[x]$ and $M=R\oplus R/(x)$. Its associated primes are
$(0)\subsetneq(x)$. All finite fragments have width one at every
order, but the global widths are $2,\infty,\ldots$. In the proof one
can take $v_{(0)}(n)=(x^n,0)$ and $v_{(x)}(n)=(0,1)$. This illustrates
why the products above run only over primes not contained in the
indexing prime.
\end{example}

\begin{corollary}[When infinitely many witnesses suffice]\label{cor:countable}
Suppose $a>1$ and $d\ge2$. If $d<\delta$, a countably infinite
family of primary witnesses is sufficient and no finite family is.
If $d\ge\delta$, no family of any cardinality covers the tests.
Moreover, a single at most countable restriction of the labels
already detects all global widths in Theorem~\ref{thm:global}.
\end{corollary}
\begin{proof}
For each of the finitely many facets $H$, take the sequence
$Q(\mathfrak m_H,n)$ in \eqref{eq:deep}, omitting any improper terms.
Every feasible finite test lies in some $O_H$ and is passed eventually
by that sequence. The lower bound follows from Theorem~\ref{thm:global}.
A nonface precludes any cover. For the last assertion restrict to
all $u_{\mathfrak p}$ and $v_{\mathfrak p}(n)$ used in the proof of
Theorem~\ref{thm:global}. The same lower bounds apply to that restriction,
and restriction cannot increase a width.
\end{proof}

\section{Prescribed nerves and the common realization}\label{sec:ideals}

\begin{proof}[Proof of Theorem~\ref{thm:common}\textup{(iii)}]
Fix a field $k$. For each minimal nonface $e$ choose $j_e\in e$
and introduce a separate variable $u_{e,i}$ for every
$i\in e\setminus\{j_e\}$. Assign the following affine equations to
the indicated vertices:
\begin{equation}\label{eq:affine}
\begin{array}{ll}
 u_{e,i}=0 & \text{at } i\in e\setminus\{j_e\},\\[2pt]
 \displaystyle\sum_{i\in e\setminus\{j_e\}}u_{e,i}=1
                &\text{at }j_e .
\end{array}
\end{equation}
The whole block is inconsistent. Every proper selection is solvable
over $k$: use all zeros if the sum equation is absent, and otherwise
put one unforced variable equal to one and all others equal to zero.
Each $e$ has at least two vertices, so each single vertex gives a
consistent system.

Add variables $z_i$ for $i\in J$ and let $R$ be the polynomial ring
in all these variables over $k$. Let $P_i$ be generated by the
equations assigned to $i$ (left side minus right side) and the
$z_j$ with $j\ne i$. Each $R/P_i$ is a polynomial ring, since each
assigned equation eliminates one variable in a separate block.
Moreover $z_i\notin P_i$ and $z_i\in P_j$ for $j\ne i$. The $P_i$
are therefore incomparable primes. For $S\subseteq J$,
\[
           \sum_{i\in S}P_i\ne R \quad\Longleftrightarrow\quad S\in\cK.
\]
Indeed, a complete block generates one, while in the absence of a
complete block the solutions just given combine with all $z_j=0$.

Set $I=\bigcap_i P_i$. This radical ideal has precisely the $P_i$
as minimal primes. More directly, $R/I$ embeds in $\bigoplus_i R/P_i$,
and
\begin{equation}\label{eq:private}
                   \Ann_R(z_i+I)=(I:z_i)=P_i.
\end{equation}
The inclusion in the direct sum gives the upper bound on the
associated primes and \eqref{eq:private} supplies every one of them.
Thus the nerve is $\cK$, and Lemma~\ref{lem:avoid} recovers it using
the marked elements $z_i+I$. Primary submodules of $R/I$ correspond
to primary ideals of $R$ containing $I$. Lemma~\ref{lem:facet}
now proves the common width assertion.
\end{proof}

The single-block inconsistency in \eqref{eq:affine} also appears,
up to an affine change of variables, in \cite[Example~3.7(a)]{anderson}.
For comparison, the face-indexed realization of \cite[Theorem~4.4]{lmk}
can be written over any field: introduce $x_\sigma$ for every nonempty
face, require $\sum_\sigma x_\sigma=1$ and at vertex $i$ set
$x_\sigma=0$ whenever $i\notin\sigma$. A common solution exists
exactly for a face, and $x_{\{i\}}$ distinguishes vertex $i$.
Enumerating all faces can be exponential in the input used here.

Our construction uses $|J|+\sum_e(|e|-1)$ variables. The displayed
intersection of affine prime ideals has polynomial description size
in the given vertices and minimal nonfaces. Expanding $I$ into a
single generating list is unnecessary.

\begin{corollary}[Coloring]\label{cor:color}
For a nonempty finite simple graph $G$ the three marked problems
can be chosen to have $w_1=\chi(G)$ and $w_1^*=\chi_f(G)$. In the
primary model the same values hold on taking the supremum over finite
fragments of the full language. Deciding whether the marked integral
first width is at most three is NP-hard for these constructions.
\end{corollary}
\begin{proof}
Use the independence complex, whose minimal nonfaces are the edges.
A cover by independent sets gives a coloring by assigning each vertex
one covering color, and color classes give a cover. The fractional
program is precisely fractional coloring. Apply Theorems~\ref{thm:common}
and~\ref{thm:nerve}. For the reduction from graph three-colorability
\cite{gj}, the input is the direct sum specified by
\eqref{eq:closed} and its marks and background, the coordinate lift
specified by the same data, or the intersection presentation above.
All are constructible in polynomial time. The input need not list
exponentially many ranks.
\end{proof}

\begin{example}[A five-cycle]\label{ex:cycle}
For $G=C_5$, five independent pairs cover each vertex twice.
Assigning each pair weight $1/2$ gives a fractional cover of cost
$5/2$, optimal since a set covers at most two vertices. Three such
pairs suffice integrally. In the primary realization the three
versions of the problem compare as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Requirements & Integral order one & Fractional order one & Order two\\
\midrule
Five marks & $3$ & $5/2$ & $\infty$\\
Supremum over finite fragments & $3$ & $5/2$ & $\infty$\\
All nonzero elements at once & $5$ & $5$ & $\infty$\\
\bottomrule
\end{tabular}
\end{center}
Here one edge already obstructs order two. In Example~\ref{ex:lead}
every pair can be passed separately. The global second width is
infinite in both cases, for different reasons.
\end{example}

\section{Tensor powers and the rate of separation}\label{sec:powers}

Let $k$ be algebraically closed, $R$ a finitely generated commutative
$k$-algebra and $M\ne0$ a finite $R$-module. For $t\ge1$ put
\[
       R_t=R^{\otimes_k t},\qquad M_t=M^{\otimes_k t}.
\]
We take primary submodules of $M_t$ as an $R_t$-module. Write
$\cP=\Ass_R M$, $a=|\cP|$ and $\cN$ as in \eqref{eq:nerve}.

\begin{theorem}[Tensor rates]\label{thm:rates}
The depth of $M_t$ equals that of $M$, and
$w_1(M_t)=w_1^*(M_t)=a^t$. If $d<\delta(M)$ and
$c_d=C_d^*(\cN)$, then
\begin{equation}\label{eq:rates}
 \bw_d^*(M_t)=c_d^t,\qquad
 c_d^t\le\bw_d(M_t)\le
       \left\lceil(1+dt\log a)c_d^t\right\rceil .
\end{equation}
In particular $\lim_{t\to\infty}\bw_d(M_t)^{1/t}=c_d$.
For $d\ge\delta(M)$ both fragment widths are infinite.
\end{theorem}
\begin{proof}
By \cite[Corollary~2.8(i)]{ha} applied successively, the associated
primes of $M_t$ are indexed by $\cP^t$. A tuple gives the sum of the
extensions of its coordinate primes to $R_t$. All intermediate rings
are Noetherian by finite generation. Contraction to each factor
recovers the corresponding prime, since the quotient is a tensor
product of nonzero $k$-algebras. In particular there are $a^t$
distinct primes and Theorem~\ref{thm:global} gives the first width.

A subset $S$ of these tuples has proper sum of primes exactly when
each coordinate projection $\pi_i S$ does. Indeed the quotient by
the sum is
\[
        \bigotimes_{i=1}^t
       \left(R\Big/\sum_{\mathfrak p\in\pi_i S}\mathfrak p\right),
\]
which is nonzero exactly when each factor is nonzero. Thus the facets
are the products of $t$ facets of $\cN$. A nonface has a nonface
projection. Conversely one can put any nonface into the first
coordinate and fix all others. This proves the depth assertion and
the infeasible case by Theorem~\ref{thm:nerve}.

Assume $d<\delta(M)$. Use ordered $d$-tuples of primes with repetitions
as rows of the test--facet incidence matrix $D$. They impose exactly
the nonempty tests of size at most $d$. Singletons imply the empty
constraint since $a\ge1$. Rearranging the $d$-tuples of $t$-tuples
by coordinate gives exactly $D^{\otimes t}$. This identifies the
covering problem with the classical hypergraph product problem
\cite[Theorems~1.6.1--1.6.2]{su}. We give the short argument to make
the dependence on $a$ and $d$ explicit.

If $x,y$ are optimal
solutions of
\[
 \min\{\mathbf1^\top x:Dx\ge\mathbf1,\ x\ge0\},\qquad
 \max\{\mathbf1^\top y:D^\top y\le\mathbf1,\ y\ge0\},
\]
then $x^{\otimes t},y^{\otimes t}$ are feasible for the product
programs and both have value $c_d^t$ by linear programming duality.

For completeness, normalize the product cover to a probability
distribution on facets. Each of the $a^{dt}$ rows is hit with
probability at least $c_d^{-t}$ per independent draw. After
$\lceil(1+dt\log a)c_d^t\rceil$ draws the expected number of missed
rows is at most $e^{-1}$. Some outcome covers every row. This gives
\eqref{eq:rates} by Theorem~\ref{thm:nerve} and the lower bound by
fractional relaxation. See also \cite{lovasz} for general covering
bounds.
\end{proof}

\begin{corollary}\label{cor:gap}
The exponential rate of the ratio of global to finite-fragment first
width is
\[
 \lim_{t\to\infty}\frac{1}{t}\log
       \frac{w_1(M_t)}{\bw_1(M_t)}=\log\frac{a}{C_1^*(\cN)}.
\]
It is positive exactly when two distinct associated primes have
proper sum. It equals $\log a$ exactly when all associated primes
lie under a common maximal ideal.
\end{corollary}
\begin{proof}
With no edge, each facet covers one vertex. One edge already saves
one unit compared with a cover by singletons, by extending the edge
and the remaining vertices to facets. A cover of total weight one
must put every positive weight on facets containing every vertex.
Theorem~\ref{thm:rates} now gives the claims.
\end{proof}

\begin{example}\label{ex:tensor}
Take $M=R=k[x,y]/(xy)$ as in Example~\ref{ex:lead}, now over an
algebraically closed field. For
\[
 R_t=k[x_1,y_1,\ldots,x_t,y_t]/(x_1y_1,\ldots,x_ty_t)
\]
all $2^t$ associated primes lie under the ideal of the origin.
Every finite fragment at every order has width one. The global
first width is $2^t$, and no finite measure covers all pairs. Yet
the powers of the ideal of the origin form a countable cover of
all finite tests, by the same degree argument as in
Example~\ref{ex:lead}.
\end{example}

\section{Conclusion}

On a finite marked language the attainable complex determines the
covering problem completely. Theorem~\ref{thm:common} produces the same marked
complex in each of three algebraic settings. In the full
membership language the nerve still computes every finite-fragment
width. The gap appears when a single choice of witnesses must work
on all fragments simultaneously. A countable family suffices for all feasible finite tests, yet no
finite measure covers even the pairs when there are two or more
associated primes. Under tensor powers the first-order gap grows
exponentially exactly when some two distinct associated primes have
proper sum, under the hypotheses of Section~\ref{sec:powers}.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}